\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1in,top=.80in,bottom=.85in]{geometry}
\usepackage[hidelinks]{hyperref}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Pp}{\mathbb P}
\newcommand{\dd}{\mathop{}\!\mathrm d}
\newcommand{\st}{\preceq_{\rm st}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\title{A stochastic order for Gaussian Ising cut energies\\ across the Nishimori tilt}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 9, 2026}
\begin{document}
\maketitle
\begin{center}\small \href{https://doi.org/10.5281/zenodo.25026525}{10.5281/zenodo.25026525}\end{center}
\begin{abstract}
In a finite zero-field Ising model with independent centered Gaussian
couplings, consider the absolute energies of edge-disjoint cuts at a Gibbs
sample. Under disorder tilted by the $n$th power of the partition function,
these energies are jointly stochastically dominated by independent folded
Gaussian variables for every real $n<1$. Equality holds at $n=1$, and the
order reverses for every $n>1$. The comparison for a cut of total coupling
variance $w$ uses the absolute value of a Gaussian with mean $\beta w$ and
variance $w$. The projected density ratio is separately even and changes
from log-concave to log-convex as $n$ crosses one. Separating cuts bound
disorder moments of the fixed-disorder two-point correlation. These include
ordinary quenched moments at $n=0$. A chain of parallel-edge bundles
attains the bounds at $n=1$.
\end{abstract}

\section{The cut law}
Let $G=(V,E)$ be a finite connected loopless graph, with parallel edges
allowed. Under $\Pp_0$ the couplings $J_e$ are independent $N(0,v_e)$ with
$v_e>0$. At inverse temperature $\beta\ge0$ write
\[
 Z(J)=\sum_{\sigma\in\{-1,1\}^V}
   \exp\!\left(\beta\sum_{e=xy}J_e\sigma_x\sigma_y\right).
\]
Spins are free and there is no external field. For $n\in\R$, draw $J$ from
$\dd\Pp_n=Z(J)^n\dd\Pp_0/\E_0 Z(J)^n$, then draw $\sigma$ with Gibbs
expectation $\langle\cdot\rangle_J$. All these tilts exist:
$2^{|V|}\le Z(J)\le 2^{|V|}\exp(\beta\sum_e|J_e|)$, with the lower
bound from Jensen's inequality for uniform spins.

For a shore $A\subset V$, its cut $C=\delta A$ consists of the edges with
one endpoint in $A$. Put $Y_e=J_e\sigma_x\sigma_y$ for $e=xy$ and
$B_C=\sum_{e\in C}Y_e$. Write $X\st X'$ if
$\E f(X)\le\E f(X')$ for every bounded coordinatewise nondecreasing Borel
function $f$.

\begin{theorem}\label{thm:cuts}
Fix nonempty, pairwise edge-disjoint cuts $C_1,\ldots,C_m$. Let
$X^{(n)}=(|B_{C_i}|)_{i=1}^m$ under the joint disorder and spin law above.
Put $w_i=\sum_{e\in C_i}v_e$ and let $N_i\sim N(\beta w_i,w_i)$ be independent.
For every $n_-<1<n_+$,
\[
 X^{(n_-)}\ \st\ X^{(1)}\ \stackrel{\rm law}{=}\
 (|N_i|)_{i=1}^m\ \st\ X^{(n_+)}.
\]
For $\beta>0$ each one-coordinate comparison is strict on every tail
$(t,\infty)$, $0<t<\infty$.
\end{theorem}

The theorem compares each tilt with $n=1$ at fixed $\beta$.
Here $n=0$ is ordinary quenched disorder. Under $\Pp_1$, each raw
coupling still has mean zero: a gauge flip at one endpoint changes its
sign and preserves the disorder law. The \emph{sampled} energies $Y_e$
are independent with means $\beta v_e$. This product law is the Gaussian
Nishimori reference \cite{nishimori,morita}. It also arises if one starts
with independent $N(\beta v_e,v_e)$ couplings and samples spins at the
same $\beta$, as shown below. Fair binary disorder can violate the
quenched comparison even on a four-cycle \cite{binary}.

\section{Projection and proof}
For a fixed spin configuration the map $J\mapsto y$ multiplies each
coordinate by $\sigma_x\sigma_y$. It preserves the centered Gaussian
density $\phi$ and preserves $Z$ by a change of summation spins. The
Gibbs denominator and the disorder tilt therefore give the joint marginal
density of $Y$ as
\begin{equation}\label{eq:gauge}
 p_n(y)=\frac{2^{|V|}}{\E_0 Z^n}\,
 \phi(y)\, e^{\beta\sum_e y_e}Z(y)^{n-1}.
\end{equation}
At $n=1$ this is the independent shifted Gaussian law by completing
squares. Starting with the shifted couplings instead gives the same
density: summing their factor $\exp(\beta\sum_e y_e\sigma_x\sigma_y)$
over $\sigma$ cancels the Gibbs denominator.

\begin{proof}[Proof of Theorem~\ref{thm:cuts}]
Write $D=\operatorname{diag}(\sqrt{v_e})$, $a_i=D\mathbf1_{C_i}$, and
$K=\operatorname{span}\{a_i\}^\perp$. Disjointness gives
$a_i\cdot a_j=w_i\mathbf1_{i=j}$. In whitened coordinates write
\[
 D^{-1}y=z+\sum_i a_i b_i/w_i,\qquad z\in K.
\]
Then $b_i=\sum_{e\in C_i}y_e$ and
$|D^{-1}y|^2=|z|^2+\sum_i b_i^2/w_i$. If $C=\bigcup_i C_i$, set
$h(z)=\beta\sum_{e\notin C}(Dz)_e$, so $\beta\sum_e y_e=h(z)+\beta\sum_i b_i$.
Dropping a constant Jacobian, the signed cut density from \eqref{eq:gauge} is
\begin{equation}\label{eq:factor}
 G_n(b)\prod_i e^{-b_i^2/(2w_i)+\beta b_i}
 \quad\text{up to normalization},\qquad
 G_n(b)=\int_K e^{-|z|^2/2+h(z)} Z(y(b,z))^{n-1}\dd z .
\end{equation}
Every fiber integral is positive and finite by the bounds on $Z$. In
dimension zero the integral is evaluation at $z=0$.

For $n<1$, the integrand is jointly log-concave in $(b,z)$ since
$\log Z$ is a log-sum-exp of linear functions. Pr\'ekopa's marginal theorem
\cite[Thm.~6]{prekopa} gives log-concavity of $G_n$. For $n>1$, fix $z$.
The integrand $I(b,z)$ is log-convex in $b$. For $0<\lambda<1$,
\[
 G_n(\lambda b+(1-\lambda)c)
 \le \int_K I(b,z)^\lambda I(c,z)^{1-\lambda}\dd z
 \le G_n(b)^\lambda G_n(c)^{1-\lambda}
\]
by H\"older's inequality. At $n=1$, $G_n$ is constant.

The sign change on $C_i=\delta A_i$ preserves $Z$ by the spin flip on
$A_i$. On whitened coordinates this orthogonal map negates $a_i$, fixes
every other $a_j$, and preserves $K$ and $h$. Changing $z$ in
\eqref{eq:factor} thus proves that $G_n$ is even in each $b_i$
separately. Along each coordinate an even log-concave function decreases
weakly on $[0,\infty)$, and an even log-convex function increases weakly
there, by interpolation between $-s$ and $s$ for $s>0$.

Let $\nu$ be the product law of the $|N_i|$. Folding
\eqref{eq:factor} replaces $e^{\beta b_i}$ by $2\cosh(\beta b_i)$
on the positive orthant. The density relative to $\nu$ is therefore
$G_n/\E_\nu G_n$. For increasing $f$, product association
\cite{harris} gives $\operatorname{Cov}_\nu(f,G_n)\le0$ for $n<1$ and
$\ge0$ for $n>1$. In one dimension the covariance is half the
expectation of the product of two differences at independent copies.
Conditioning successively on coordinates extends the sign to product
measures, with truncation for unbounded $G_n$. This proves the order.

For strictness take $\beta>0$ and fix all $b_j$ except $b_i$.
The all-plus spin in $Z(y)$ contributes $e^{h(z)+\beta\sum_j b_j}$.
Hence as $b_i\to+\infty$, $G_n(b)\to0$ for $n<1$ by dominated
convergence, and $G_n(b)\to\infty$ for $n>1$ by Fatou's lemma.
For the former, $Z^{n-1}\le (2^{|V|})^{n-1}$ gives a Gaussian
dominator. Thus, for $f=\mathbf1_{\{b_i>t\}}$, the one-dimensional
covariance at fixed other coordinates has strict sign: the folded
Gaussian gives positive mass below $t$ and arbitrarily far above it.
Averaging over the other independent coordinates preserves this sign.
\end{proof}

On two vertices joined by a single edge, or by parallel edges of total
variance $w$, the only cut has $|B|=|S|$ with $S=\sum_eJ_e$ and
$Z=4\cosh(\beta S)$. Relative to $|N(\beta w,w)|$, the folded density is
proportional to $\cosh(\beta |S|)^{n-1}$. This gives the sharp tilt
boundary already on the one-edge graph.

\section{Separating cuts and correlations}
\begin{corollary}\label{cor:cor}
Suppose the cuts $C_i=\delta A_i$ are pairwise edge-disjoint and each
separates $u$ from $v$. For $n\le1$ and
real $q\ge1$, the fixed-disorder correlation $f_J=\langle\sigma_u\sigma_v\rangle_J$
satisfies
\[
 \E_n |f_J|^q \le \prod_i\E\tanh^q(\beta |N_i|).
\]
In particular, with $\Phi$ the standard Gaussian distribution function,
\begin{equation}\label{eq:cor}
 \E_n|f_J|\le \prod_i\bigl(2\Phi(\beta\sqrt{w_i})-1\bigr).
\end{equation}
\end{corollary}
\begin{proof}
Fix $J$ and partition spin configurations into orbits of the shore
flips. On the orbit of $s$, let $\epsilon_i=\pm1$ specify whether to flip
$A_i$. The $2^m$ configurations are distinct: any nonempty collection of
flips changes the sign of the spin product on every edge in any selected
cut. Disjointness makes all other cuts invariant under that flip. The Gibbs
weight on the orbit is proportional to
$\prod_i e^{\beta\epsilon_i B_{C_i}(s)}$, and the endpoint product is
$s_u s_v\prod_i\epsilon_i$. Its orbit average is
$s_u s_v\prod_i\tanh(\beta B_{C_i}(s))$, constant as the representative
varies. In particular the exact fixed-$J$ identity is
\[
 f_J=\left\langle\sigma_u\sigma_v\prod_i\tanh(\beta B_{C_i})\right\rangle_J .
\]
Jensen's inequality and Theorem~\ref{thm:cuts} now apply to the product
of the $q$th powers of the absolute hyperbolic tangents. For $N\sim
N(\beta w,w)$ with density $p$, $p(x)/p(-x)=e^{2\beta x}$, so on
$x>0$ one has $\tanh(\beta x)(p(x)+p(-x))=p(x)-p(-x)$.
Integration gives $2\Phi(\beta\sqrt w)-1$.
\end{proof}

For example, take a strip with $d+1$ columns and $M$ sites per column,
free ends and free or periodic transverse boundary, with independent
unit-variance bonds between nearest neighbors. There are $d$ disjoint
column cuts separating any opposite-end vertices. Writing $\bar\Phi=1-\Phi$,
\eqref{eq:cor} gives
\[
 \E_n|f_J|\le [1-2\bar\Phi(\beta\sqrt M)]^d
 \le \exp[-2d\bar\Phi(\beta\sqrt M)].
\]
If $\beta^2 M\le(2-\varepsilon)\log d$ for fixed $0<\varepsilon<2$,
the Gaussian tail estimate $\bar\Phi(x)\sim
e^{-x^2/2}/(x\sqrt{2\pi})$ bounds this by
$\exp[-c_\varepsilon d^{\varepsilon/2}/\sqrt{\log d}]$ for large $d$.
For ordinary quenched disorder, a simpler bound also gives logarithmic
width: $|B_C|\le\sum_{e\in C}|J_e|$ and
$1-\tanh x\ge e^{-2x}$ for $x\ge0$ yield
$\E_0|f_J|\le\exp(-d\rho^M)$ with $\rho=\E_0e^{-2\beta|J_e|}$.
The Gaussian result gives the explicit folded-normal factor per cut.

The product in \eqref{eq:cor} is sharp over finite graphs at $n=1$.
Join successive vertices of a path by bundles of parallel edges and put
$S_i=\sum_{e\text{ in bundle }i}J_e$. The adjacent spin products on a
path vary freely, giving $f_J=\prod_i\tanh(\beta S_i)$ between its ends
and $Z=2\prod_i2\cosh(\beta S_i)$. Under $\Pp_1$ the $|S_i|$ are
independent with the stated folded laws, so equality holds for every
$q\ge1$. For $d$ bundles of common total variance $w=w(d)$, take
$\beta^2w=2\log d-\log\log d+c+o(1)$ with fixed $c\in\R$. The same
Gaussian tail estimate gives $2d\bar\Phi(\beta\sqrt{w})\to
e^{-c/2}/\sqrt{\pi}$, so the endpoint correlation in absolute mean tends
to $\exp[-e^{-c/2}/\sqrt{\pi}]$ under $\Pp_1$. This crossover describes
the sharp finite-graph bound. The strip estimate itself gives only an
upper bound on strip correlations.

\end{document}